\pdftrailerid{}
\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[hidelinks,pdfcreator={},pdfproducer={}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAsp}{\mathbb{A}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\PO}{\operatorname{PO}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\frakgl}{\mathfrak{gl}}
\newcommand{\fraksl}{\mathfrak{sl}}
\newcommand{\frakm}{\mathfrak{m}}
\newcommand{\frakb}{\mathfrak{b}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calW}{\mathcal{W}}

\title{\textbf{Murphy's Law and Non-Reducedness of Graph Commutation and RAAG Representation Schemes in Matrix Size Three}}
\author{Whetstone Math Research Group}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a finite simple graph $\Gamma = (V, E)$, let $L_\Gamma$ be the associated partially commutative Lie algebra and $A_\Gamma$ the right-angled Artin group (RAAG). Over $\Spec\Z$, the representation schemes $\Rep(L_\Gamma, \frakgl_d)$ and $\Rep(A_\Gamma, \GL_d)$ are defined solely by pairwise matrix commutation $[X_u, X_v] = 0$ along edges $\{u, v\} \in E$. For $d \le 2$, generalized binomial edge ideals force both schemes to be reduced for every graph $\Gamma$ over every field (including characteristic~$2$). We prove that $d = 3$ is the exact threshold for arbitrary scheme-theoretic pathology: every singularity type of finite type over $\Z$ occurs, up to smooth equivalence, on an open subscheme of $\Rep(L_\Gamma, \frakgl_d)$ and $\Rep(A_\Gamma, \GL_d)$ for every $d \ge 3$, with $\Gamma$ chosen finite, connected, bipartite, and $C_4$-free (girth $\ge 6$). In particular, generically non-reduced irreducible components already appear at matrix size $d = 3$ on bipartite graphs without $4$-cycles, contrasting with ordinary commuting tuples ($\Gamma = K_n$), where in characteristic~$0$ Jelisiejew and \v{S}ivic proved generic reducedness for all $d \le 7$ and constructed generically non-reduced components for $d \ge 8, n \ge 4$.

The proof introduces an integral, cover-free $2$-pendant projector-forcing gadget over $\Spec\Z$ (relying only on Cayley--Hamilton and Newton's trace identity, with zero divisions by $2$ or $3$), a scheme-theoretic bipartite weak-incidence bridge, direct fresh-label arithmetic circuits with Pappus-minus-one-edge replacement, an exact $e(e-1)=0$ doubling removal, and an \'etale ordered spectral-decomposition transfer to all $d \ge 3$. We exhibit an explicit $135$-vertex, $171$-edge bipartite graph $\Gamma_{\mathrm{nilp}}$ of exact girth~$6$ whose $3\times 3$ commutation scheme contains a nonempty open subscheme admitting a smooth surjective morphism to $\Spec\Z[c,(c-1)^{-1},t]/(t^2)$ over every field (using an explicit smooth alternative chart in the dual incidence factor). Finally, we establish an explicit characteristic-$0$ multilinear trace nilpotent on the $5$-cycle $C_5$ at $d = 3$ (disproving any naive $C_4$-free reducedness conjecture) and prove local and generic reducedness of all stars $K_{1,m}$ at $d = 3$ ($\mathrm{char}\,k \neq 2, 3$).
\end{abstract}

\tableofcontents

\section{Introduction and Summary of Results}
\label{sec:intro}

\subsection{Graph Commutation Schemes and RAAG Representation Schemes}
Let $\Gamma = (V, E)$ be a finite simple undirected graph. The \emph{partially commutative Lie algebra} $L_\Gamma$ and the \emph{right-angled Artin group} (RAAG) $A_\Gamma$ are presented by
\begin{align*}
L_\Gamma &\;:=\; \operatorname{Lie}\langle x_v : v \in V \mid [x_u, x_v] = 0 \text{ for } \{u,v\} \in E \rangle,\\
A_\Gamma &\;:=\; \langle g_v : v \in V \mid g_u g_v = g_v g_u \text{ for } \{u,v\} \in E \rangle.
\end{align*}
For every integer $d \ge 1$, the affine $\Z$-schemes representing Lie-algebra and group homomorphisms into $\frakgl_d$ and $\GL_d$ are
\begin{align*}
\Rep(L_\Gamma, \frakgl_d) &\;:=\; \Spec\Bigl(\Z\bigl[(X_v)_{v \in V}\bigr] \big/\bigl([X_u, X_v] = 0 : \{u, v\} \in E\bigr)\Bigr),\\
\Rep(A_\Gamma, \GL_d) &\;:=\; \Spec\Bigl(\Z\bigl[(g_v)_{v \in V},\, \det(g_v)^{-1}\bigr] \big/\bigl(g_u g_v - g_v g_u = 0 : \{u, v\} \in E\bigr)\Bigr),
\end{align*}
where $[X_u, X_v] = 0$ denotes the ideal generated by all $d^2$ matrix entries of $X_u X_v - X_v X_u$.

A first elementary observation is that the Lie-algebra and RAAG representation schemes have identical reducedness and generic reducedness over every field $k$ (without invoking any exponential or Cayley map).

\begin{lemma}[Lie-Algebra vs.\ RAAG Reducedness Equivalence]\label{lem:lie-raag}
For every field $k$, finite simple graph $\Gamma = (V, E)$, and integer $d \ge 1$, the translation $g_v = I_d + X_v$ identifies $\Rep(A_\Gamma, \GL_d)_k$ with the principal open subscheme $D(f) \subset \Rep(L_\Gamma, \frakgl_d)_k$ where $f := \prod_{v \in V} \det(I_d + X_v)$. Because $R_{\Gamma, d} := k[\Rep(L_\Gamma, \frakgl_d)_k]$ is positively graded and $f$ has constant term $1$, multiplication by $f$ is injective on $R_{\Gamma, d}$ and $D(f)$ meets every irreducible component. Consequently:
\begin{multline*}
\Rep(L_\Gamma, \frakgl_d)_k \text{ is reduced (resp.\ generically reduced)} \\
\Longleftrightarrow\;
\Rep(A_\Gamma, \GL_d)_k \text{ is reduced (resp.\ generically reduced)}.
\end{multline*}
\end{lemma}
\begin{proof}
Since $[I_d + X_u, I_d + X_v] = [X_u, X_v]$, the change of variables $g_v = I_d + X_v$ is a $k$-automorphism of $\Rep(L_\Gamma, \frakgl_d)_k$ sending $0$ to $(I_d, \dots, I_d)$ and identifying $\Rep(A_\Gamma, \GL_d)_k$ with $R_{\Gamma, d}[f^{-1}]$. For any nonzero $h \in R_{\Gamma, d}$, let $h_m \neq 0$ be its lowest-degree homogeneous part; the lowest-degree part of $f h$ is $1 \cdot h_m \neq 0$, so $f$ is a non-zerodivisor in $R_{\Gamma, d}$. Hence $R_{\Gamma, d} \hookrightarrow R_{\Gamma, d}[f^{-1}]$ is injective (preserving reducedness) and $D(f)$ meets every minimal prime (preserving generic reducedness).
\end{proof}

\subsection{The Sharp \texorpdfstring{$d \le 2$}{d <= 2} Baseline}
At $d = 1$ every graph commutation scheme is an affine space $\AAsp^{|V|}$. At $d = 2$, the coordinate ring is already completely controlled by generalized binomial edge ideals~\cite{HHHKR10,Rau13} in \emph{every} characteristic, including characteristic~$2$.

\begin{proposition}[All-Graph, All-Characteristic Reducedness at $d = 2$]\label{prop:d2-reduced}
For every finite simple graph $\Gamma = (V, E)$ and every field $k$ (including $\mathrm{char}\,k = 2$), both $\Rep(L_\Gamma, \frakgl_2)_k$ and $\Rep(A_\Gamma, \GL_2)_k$ are reduced.
\end{proposition}
\begin{proof}
Write each $2 \times 2$ matrix as $X_v = s_v I_2 + \begin{psmallmatrix} a_v & b_v \\ c_v & 0 \end{psmallmatrix}$, an integral invertible change of variables over $\Z$ even in characteristic~$2$ ($s_v = (X_v)_{22}$, $a_v = (X_v)_{11} - (X_v)_{22}$). For any edge $\{u, v\} \in E$,
\[
[X_u, X_v] \;=\; \begin{pmatrix} b_u c_v - c_u b_v & a_u b_v - b_u a_v \\ c_u a_v - a_u c_v & c_u b_v - b_u c_v \end{pmatrix},
\]
whose entries are, up to signs, precisely the three $2 \times 2$ minors of the $3 \times 2$ matrix $\begin{psmallmatrix} a_u & a_v \\ b_u & b_v \\ c_u & c_v \end{psmallmatrix}$. Thus $k[\Rep(L_\Gamma, \frakgl_2)_k] \cong k[s_v : v \in V] \otimes_k (k[a_v, b_v, c_v]/J_{3, \Gamma})$, where $J_{3, \Gamma}$ is the generalized binomial edge ideal of Rauh~\cite{Rau13}. By~\cite[Thm.~2, Cor.~4]{Rau13}, $J_{3, \Gamma}$ admits a reduced Gr\"obner basis with square-free initial terms over every field $k$ (the S-polynomial reductions use only $\pm 1$ coefficients), hence is radical. Reducedness of $\Rep(A_\Gamma, \GL_2)_k$ follows by Lemma~\ref{lem:lie-raag}.
\end{proof}

\subsection{Main Results}
Our main theorems show that moving from $d = 2$ to $d = 3$ crosses an immediate, sharp threshold from universal reducedness to \emph{Murphy's Law} in the sense of Vakil~\cite{Vak06}: arbitrary finite-type arithmetic singularities occur up to smooth equivalence on open subschemes of $\Rep(L_\Gamma, \frakgl_d)$ and $\Rep(A_\Gamma, \GL_d)$ for every $d \ge 3$, even when $\Gamma$ is restricted to finite connected bipartite graphs of girth at least~$6$ (no triangles and no $4$-cycles).

\begin{enumerate}\renewcommand{\labelenumi}{\textbf{Theorem~\Alph{enumi}.}}
\item \textbf{(Integral $2$-Pendant Projector-Forcing and Incidence Bridge; Section~\ref{sec:gate-b}).}
Let $\calP_{\mathrm{proj}} \subset \mathrm{Mat}_{3\times 3, \Z}$ be the closed $\Z$-scheme of rank-$1$ projectors ($\wedge^2 P = 0$, $\Tr(P) = 1$), isomorphic to $(\PP^2_{\Z} \times (\PP^2_{\Z})^\vee) \setminus \calD_{\mathrm{inc}}$. On the $2$-pendant star $\mathcal{S} = \Spec\Z[X, Y, Z]/([X,Y], [X,Z])$, there is an explicit open subscheme $U_{\mathrm{force}} \subset \mathcal{S}$ on which $X$ admits a unique integral decomposition $X = \lambda I_3 + \mu P$ ($\lambda \in \calO$, $\mu \in \calO^\times$, $P \in \calP_{\mathrm{proj}}$) with \emph{no \'etale cover and no division by $2$ or $3$}, such that the forgetful map $U_{\mathrm{force}} \to \AAsp^1_{\Z} \times \GG_{m, \Z} \times \calP_{\mathrm{proj}}$ is smooth and surjective of relative dimension~$10$ over $\Spec\Z$. For any finite bipartite graph $B = (V_P \sqcup V_L, E(B))$, attaching two pendant vertices per vertex of $B$ yields a graph $\Gamma(B)$ (preserving bipartiteness and girth) and an open subscheme $U_{\mathrm{force}}(B) \subset \Rep(L_{\Gamma(B)}, \frakgl_3)$ that is smooth of relative dimension $12|V(B)|$ over an explicit open $\Omega_B \subset \calI_B \times_{\Z} \calI_B^{\mathrm{dual}}$ of the doubled weak projective incidence scheme $\calI_B$ (and likewise for $\Rep(A_{\Gamma(B)}, \GL_3)$).

\item \textbf{(Murphy's Law Over $\Spec\Z$ for All $d \ge 3$ on Girth-$\ge 6$ Bipartite Graphs; Section~\ref{sec:universality}).}
Let $S$ be any scheme of finite type over $\Spec\Z$, and let $d \ge 3$. There exists a finite connected bipartite graph $\Gamma$ of girth at least~$6$ such that both $\Rep(L_\Gamma, \frakgl_d)$ and $\Rep(A_\Gamma, \GL_d)$ contain an open subscheme smoothly equivalent to $S$ over $\Spec\Z$ (i.e., connected to $S$ by a zigzag of smooth morphisms with nonempty geometric fibers over every point of the target, after passing to a finite disjoint union of affine opens of $S$). In particular, for every $d \ge 3$, there exist finite $C_4$-free bipartite graphs $\Gamma$ of girth~$6$ whose Lie-algebra and RAAG representation schemes possess generically non-reduced irreducible components over every field $k$; by Proposition~\ref{prop:d2-reduced}, matrix size $d = 3$ is optimal.

\item \textbf{(Explicit $135$-Vertex Girth-$6$ Generically Non-Reduced Witness; Section~\ref{sec:witness}).}
We construct an explicit finite bipartite incidence graph $B_{\mathrm{nilp}}$ ($23$ points, $22$ lines, $81$ edges, exact girth~$6$) and its $2$-pendant graph $\Gamma_{\mathrm{nilp}} = \Gamma(B_{\mathrm{nilp}})$ ($135$ vertices, $171$ edges, bipartite, exact girth~$6$). By exact symbolic elimination over $\Z[c, (c-1)^{-1}, s]$, the framed incidence chart of $B_{\mathrm{nilp}}$ is scheme-theoretically isomorphic to $\Spec\Z[c, (c-1)^{-1}, t]/(t^2)$ over $\Spec\Z$ (all $39$ join/meet transversality scales are units in $\Z[c, (c-1)^{-1}]$ and the $81$st incidence is $-(s-c-1)^2$), while an alternative chart constructing the final line as $Z \times Q_2$ yields the smooth scheme $\Spec\Z[s, (s-2)^{-1}]$. Pairing these two charts across $\calI_{B_{\mathrm{nilp}}} \times \calI_{B_{\mathrm{nilp}}}^{\mathrm{dual}}$ produces a nonempty open subscheme of $\Rep(L_{\Gamma_{\mathrm{nilp}}}, \frakgl_3)_k$ and $\Rep(A_{\Gamma_{\mathrm{nilp}}}, \GL_3)_k$ smoothly covering $\Spec k[c, (c-1)^{-1}, t]/(t^2)$ over every field $k$.

\item \textbf{(Cycle Obstruction $C_5$ and Star Reducedness at $d = 3$; Section~\ref{sec:c5-forests}).}
On the $5$-cycle $C_5$, the multilinear cyclic trace polynomial $F = \Tr(A_0 A_2 A_4 A_1 A_3) - \Tr(A_0 A_3 A_1 A_4 A_2)$ lies in $\sqrt{I_{C_5, 3}} \setminus I_{C_5, 3}$ in characteristic~$0$, proved via a $4$-value $S_5$ weight functional annihilating all $25$ translates of the $4$-letter antisymmetrizer and all commuting-edge swaps while $L(F) = 6 \neq 0$. Thus $C_4$-freeness does not imply reducedness at $d = 3$. By contrast, every star $K_{1,m}$ is reduced away from $\{B \in k I_3,\, \dim\bigcap_i C(A_i) \ge 2\}$ and is \emph{generically reduced} in characteristic~$0$ or $p \ge 5$ (Proposition~\ref{prop:forests} and Corollary~\ref{cor:star-gen-red}), leaving global star reducedness and general forest reducedness at $d = 3$ open.
\end{enumerate}

\subsection{Prior-Art Positioning}
Our results sit at the intersection of four literatures; we separate prior incidence and representation universality results from our matrix-commutation forcing and transfer theorems:
\begin{itemize}
\item \emph{Projective incidence and orthogonal realization universality:}
Mn\"ev--Vakil universality for projective incidences and matroids~\cite{Mne88,Laf03,Vak06,Pay08,LV13} and non-radical $3$-dimensional Lov\'asz--Saks--Schrijver orthogonal ideals~\cite{CW18} have seen substantial recent progress on sparse and $C_4$-free graphs. In particular, Hsu~\cite{Hsu26a} (building on Lee--Vakil~\cite{LV13}; see also~\cite{Hsu26b,Hsu26c}) established scheme-theoretic universality over $\Z$ for orthogonal realization schemes of connected bipartite $C_4$-free graphs (which on bipartite graphs correspond to weak projective incidence opens), and Roy~\cite{Roy26} proved sparse incidence universality over $\Z[1/2]$ and degree-threshold nilpotence results. On the gadget side, Dobler--Kobourov--Mondal--N\"ollenburg~\cite{DKMN24} introduced a combinatorial Pappus anchor gadget, and K\"uhne--Larson~\cite{KL25} analyzed scheme-theoretic Pappus relations over commutative rings. Our Section~\ref{sec:universality} contributes a self-contained direct fresh-label integral circuit construction with a smooth all-characteristic Pappus-minus-one-edge morphism and an explicit smooth dual-branch factor ($e(e-1)=0$), while our main new results are the integral $2$-pendant matrix-commutation forcing (Theorem~A), RAAG / $L_\Gamma$ universality at $d = 3$ and \'etale spectral transfer to all $d \ge 3$ (Theorem~B), the explicit girth-$6$ witness $\Gamma_{\mathrm{nilp}}$ (Theorem~C), and the $C_5$ trace nilpotent (Theorem~D).
\item \emph{Representation-variety universality~\cite{KM98,KM15}:} Kapovich and Millson~\cite{KM98} introduced a scheme-sensitive functional-arrangement construction realizing integer-coefficient polynomial systems over $\Q$ inside character varieties $\Hom(G, \PO(3))//\PO(3)$ of non-right-angled Artin and Shephard groups, and in~\cite{KM15} realized rational affine scheme germs via Coxeter groups using label-$2$ (commutation) relations on almost all incidence edges and label-$4$ relations on two exceptional edges. Theorem~B removes all auxiliary noncommutation relations via an integral local forcing gadget, works integrally over $\Spec\Z$ (all characteristics) in $\frakgl_d/\GL_d$ for all $d \ge 3$, and restricts to bipartite graphs of girth~$\ge 6$.
\item \emph{Commuting schemes ($\Gamma = K_n$)~\cite{Tho85M,Gur92,JS21,SY26}:} For ordinary commuting pairs ($\Gamma = K_2$), reducedness at $d = 3$ was proved in Mary L.\ Thompson's thesis~\cite{Tho85M} and for connected reductive groups in characteristic~$0$ or sufficiently large characteristic by Sempliner--Yang~\cite{SY26}. In characteristic~$0$, Jelisiejew and \v{S}ivic~\cite{JS21} proved generic reducedness for all commuting tuples of matrix size $d \le 7$ and constructed generically non-reduced components for every $d \ge 8$ and tuple length $n \ge 4$. Theorem~B shows that permitting selected pairs \emph{not} to commute shifts generic non-reducedness down to $d = 3$ in every characteristic (while leaving everywhere reducedness of $K_n$ for $n \ge 3, d \le 7$ untouched).
\item \emph{RAAG invariants, holonomy Lie algebras, and topology:} Papadima--Suciu~\cite{PS06} studied resonance and characteristic varieties of RAAGs, and M\u{a}cinic--Papadima--Popescu--Suciu~\cite[\S6, Eq.~(36)]{MPPS17} identified the holonomy Lie algebra of $A_\Gamma$ with $L_\Gamma$, analyzing flat connections $[\omega_u, \omega_v] = 0$ on graph edges in $\fraksl_2$ and noting the failure of such descriptions for higher-rank Lie algebras. Kambites~\cite{Kam09} characterized $F_2 \times F_2 \le A_\Gamma$ by induced $C_4$'s, and Bao--Chakraborty--Duncan--Larson--McBride~\cite{BCDLM25} studied topological connectedness of $\Hom(A_\Gamma, G)$ for compact Lie groups $G$.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_gadget_and_bridge.pdf}
\caption{Architecture of Theorems~A and~B. (a)~The integral $2$-pendant forcing gadget $U_{\mathrm{force}}$ extracts $X_v = \lambda I_3 + \mu P_v$ over $\Spec\Z$ with no \'etale cover and no division by $2$ or $3$. (b)~The bipartite incidence bridge, $e(e-1)=0$ doubling removal, and \'etale ordered spectral decomposition transfer Murphy's Law to all $d \ge 3$ on girth-$\ge 6$ bipartite graphs.}
\label{fig:gadget}
\end{figure}

\section{Integral \texorpdfstring{$2$}{2}-Pendant Projector-Forcing and Incidence Bridge (Theorem~A)}
\label{sec:gate-b}

Throughout this section, $R$ denotes an arbitrary commutative ring with $1$ (possibly with nilpotents and of arbitrary characteristic, including $2$ and $3$).

\subsection{Universal Rank-\texorpdfstring{$1$}{1} Projector Scheme and Commutation Ideal}

\begin{lemma}[Closed Universal Rank-$1$ Projector Scheme over $\Spec\Z$]\label{lem:proj-scheme}
Let $\calD_{\mathrm{inc}} \subset \PP^2_{\Z} \times_{\Z} (\PP^2_{\Z})^\vee$ be the universal incidence divisor $\{\varphi(u) = 0\}$, and let $\calP_{\mathrm{proj}} \subset \mathrm{Mat}_{3\times 3, \Z}$ be the closed $\Z$-subscheme cut out by the equations
\begin{equation}\label{eq:proj-def}
\wedge^2 P \;=\; 0 \quad (\text{all nine } 2\times 2 \text{ minors vanish}), \qquad \Tr(P) \;=\; 1.
\end{equation}
Then $P^2 = P$ holds identically on $\calP_{\mathrm{proj}}$, and the morphism
\[
\bigl(\PP^2_{\Z} \times_{\Z} (\PP^2_{\Z})^\vee\bigr) \setminus \calD_{\mathrm{inc}} \;\xrightarrow{\;\sim\;}\; \calP_{\mathrm{proj}},
\qquad
(L, H) \;\longmapsto\; \text{projector onto } L \text{ along } H
\]
(given Zariski-locally on trivializations by $([u], [\varphi]) \mapsto u \varphi / \varphi(u)$) is an isomorphism of $\Z$-schemes. In particular, $\calP_{\mathrm{proj}}$ is closed in $\mathrm{Mat}_{3\times 3, \Z}$, smooth over $\Spec\Z$ of relative dimension~$4$, and geometrically integral in every fiber.
\end{lemma}
\begin{proof}
Over any ring $R$, a pair $(L, H)$ of a rank-$1$ direct summand $L \subset R^3$ and a complementary rank-$2$ direct summand $H \subset R^3$ ($R^3 = L \oplus H$) defines a unique endomorphism $P \in M_3(R)$ projecting onto $L$ along $H$; Zariski-locally $L = R u$ and $H = \ker \varphi$ with $\varphi(u) = 1$, giving $P = u\varphi$, which visibly satisfies $\wedge^2 P = 0$, $\Tr(P) = \varphi(u) = 1$, and $P^2 = P$.

Conversely, let $P \in \calP_{\mathrm{proj}}(R)$. Because $P_{00} + P_{11} + P_{22} = \Tr(P) = 1$, the three principal opens $D(P_{ii})$ cover $\Spec R$. On $D(P_{00})$, setting $u := \operatorname{col}_0(P)$ and $\varphi := P_{00}^{-1} \operatorname{row}_0(P)$, the $2\times 2$ minor equations $P_{00} P_{ij} = P_{i0} P_{0j}$ give $P = u \varphi$ identically in $M_3(R_{P_{00}})$. Taking traces gives $\varphi(u) = \Tr(u\varphi) = \Tr(P) = 1$, whence $P^2 = (u\varphi)(u\varphi) = \varphi(u) u\varphi = P$ automatically. Thus $L := \im(P) = R_{P_{00}} u$ and $H := \ker(P) = \ker(\varphi)$ give $R_{P_{00}}^3 = L \oplus H$ with canonical gluing across $D(P_{00}), D(P_{11}), D(P_{22})$, supplying a two-sided inverse over $\Spec\Z$. (Note that the minor equations $\wedge^2 P = 0$ are essential in characteristic~$2$ to exclude $I_3$, since $\Tr(I_3) = 3 \equiv 1 \pmod 2$.)
\end{proof}

\begin{lemma}[Scheme-Theoretic Commutation of Rank-$1$ Projectors over $\Spec\Z$]\label{lem:proj-comm}
Let $P_1, P_2 \in \calP_{\mathrm{proj}}(R)$ correspond locally to $(u_1, \varphi_1)$ and $(u_2, \varphi_2)$ with $\varphi_i(u_i) = 1$. On the open locus of $\Spec R$ where $u_1 \wedge u_2 \in \wedge^2 R^3$ is unimodular (i.e., $\im(P_1) + \im(P_2)$ is a rank-$2$ direct summand of $R^3$), the ideal $I([P_1, P_2]) \subset R$ generated by the nine entries of $[P_1, P_2]$ satisfies
\[
I\bigl([P_1, P_2]\bigr) \;=\; \bigl(\varphi_1(u_2),\; \varphi_2(u_1)\bigr) \;\subset\; R.
\]
\end{lemma}
\begin{proof}
Zariski-locally on $\Spec R$, extend $u_1, u_2$ to an $R$-basis $(e_1, e_2, e_3)$ of $R^3$. Set $\alpha := \varphi_1(u_2)$ and $\beta := \varphi_2(u_1)$. Then $[P_1, P_2] = \alpha e_1 \varphi_2 - \beta e_2 \varphi_1$, so every entry lies in $(\alpha, \beta)$. Conversely, the $(1, 2)$ entry is $\alpha \varphi_2(u_2) = \alpha$ and the $(2, 1)$ entry is $-\beta \varphi_1(u_1) = -\beta$. Hence $I([P_1, P_2]) = (\alpha, \beta)$ identically in $R$.
\end{proof}

\subsection{The Cover-Free Integral \texorpdfstring{$2$}{2}-Pendant Forcing Gadget}

\begin{theorem}[Integral $2$-Pendant Forcing Gadget]\label{thm:forcing-gadget}
Let $\mathcal{S} := \Spec\Z[X, Y, Z] / ([X, Y], [X, Z])$ be the $3\times 3$ commutation scheme of the $2$-pendant star $K_{1,2}$ over $\Spec\Z$, and for $(X, Y, Z) \in \mathcal{S}(R)$ let $\Phi_{Y, Z} : M_3(R) \to M_3(R)^{\oplus 2}$ be the $R$-linear map $M \mapsto ([M, Y], [M, Z])$. Define the open subscheme $U_{\mathrm{force}} \subset \mathcal{S}$ by three open conditions:
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item $I_3 \wedge X \in \wedge^2 M_3(R)$ is unimodular, so $\calW := R I_3 \oplus R X \subset M_3(R)$ is a rank-$2$ direct summand;
\item the induced map $\overline{\Phi}_{Y, Z} : M_3(R)/\calW \to M_3(R)^{\oplus 2}$ is a split injection (equivalently, in any local basis $\{I_3, X, E_3, \dots, E_9\}$ of $M_3(R)$, the $7$ columns $\Phi_{Y, Z}(E_3), \dots, \Phi_{Y, Z}(E_9)$ admit a unit $7\times 7$ minor), forcing $\ker(\Phi_{Y, Z}) = R I_3 \oplus R X$ and therefore unique $a, b \in R$ with $X^2 = a X + b I_3$;
\item the discriminant $a^2 + 4 b \in R^\times$ is a unit.
\end{enumerate}
Then on $U_{\mathrm{force}}$, setting $\lambda := \Tr(X) - a \in R$ and $\mu := 3 a - 2 \Tr(X) \in R$:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item $\lambda^2 - a \lambda - b = 0$ and $\mu^2 = a^2 + 4 b \in R^\times$ hold identically in $R$;
\item $\chi_X(T) = (T - \lambda)^2 (T - \lambda - \mu)$ in $R[T]$, and $P := \mu^{-1}(X - \lambda I_3) \in \calP_{\mathrm{proj}}(R)$ is the unique rank-$1$ projector with $X = \lambda I_3 + \mu P$;
\item the forgetful morphism
\[
\pi_{\mathrm{force}} : U_{\mathrm{force}} \;\longrightarrow\; \AAsp^1_{\Z} \times_{\Z} \GG_{m, \Z} \times_{\Z} \calP_{\mathrm{proj}},
\qquad
(X, Y, Z) \;\longmapsto\; (\lambda, \mu, P)
\]
is smooth and surjective of relative dimension~$10$ over $\Spec\Z$.
\end{enumerate}
Moreover, on the open group subscheme $U_{\mathrm{force}}^{\GL_3} := U_{\mathrm{force}} \cap \Rep(A_{K_{1,2}}, \GL_3)$, we have $\det(X) = \lambda^2 (\lambda + \mu)$, so $\pi_{\mathrm{force}}$ restricts to a smooth surjective morphism onto $\{\lambda \in R^\times,\, \lambda + \mu \in R^\times\} \times \calP_{\mathrm{proj}}$ (which has nonempty geometric fibers over every prime, including $\overline{\F}_2$, though $X$ has no $\F_2$-points).
\end{theorem}
\begin{proof}
\emph{(a)--(b)} On $U_{\mathrm{force}}(R)$, since $\Phi_{Y,Z}(I_3) = \Phi_{Y,Z}(X) = 0$ identically, condition~(2) forces $\ker(\Phi_{Y,Z}) = C(Y) \cap C(Z) = R I_3 \oplus R X$. Because $C(Y) \cap C(Z)$ is an $R$-subalgebra of $M_3(R)$ containing $X$, we have $X^2 \in R I_3 \oplus R X$, yielding unique $a, b \in R$ with $X^2 = a X + b I_3$.

Let $\chi_X(T) = T^3 - t_1 T^2 + t_2 T - t_3$ be the characteristic polynomial of $X$ ($t_1 = \Tr(X)$, $t_3 = \det(X)$). By Cayley--Hamilton over $\Z$, $X^3 - t_1 X^2 + t_2 X - t_3 I_3 = 0$. Substituting $X^2 = a X + b I_3$ and $X^3 = (a^2 + b) X + a b I_3$ gives
\[
(a^2 + b - t_1 a + t_2) X + (a b - t_1 b - t_3) I_3 \;=\; 0.
\]
By condition~(1), $\{I_3, X\}$ is $R$-linearly independent, so both coefficients vanish identically in $R$:
\[
t_2 \;=\; t_1 a - a^2 - b, \qquad t_3 \;=\; b(a - t_1) \;=\; -b \lambda.
\]
Taking traces of $X^2 - a X - b I_3 = 0$ gives $\Tr(X^2) - a t_1 - 3 b = 0$. Substituting Newton's identity $\Tr(X^2) = t_1^2 - 2 t_2$ over $\Z$ (requiring no division by $2$) yields
\[
t_1^2 - 2(t_1 a - a^2 - b) - a t_1 - 3 b \;=\; t_1^2 - 3 a t_1 + 2 a^2 - b \;=\; 0.
\]
Writing $t_1 = a + \lambda$ transforms this identically into $\lambda^2 - a \lambda - b = 0$ in $R$. Consequently, $\mu = a - 2\lambda$ satisfies $\mu^2 = a^2 - 4a\lambda + 4\lambda^2 = a^2 + 4(\lambda^2 - a\lambda) = a^2 + 4b \in R^\times$, proving~(a).

Substituting $b = \lambda^2 - a\lambda$ into $t_1, t_2, t_3$ gives $t_1 = 2\lambda + (\lambda + \mu)$, $t_2 = \lambda^2 + 2\lambda(\lambda + \mu)$, and $t_3 = \lambda^2(\lambda + \mu)$, hence $\chi_X(T) = (T - \lambda)^2(T - \lambda - \mu)$ identically in $R[T]$ and $\det(X) = \lambda^2(\lambda + \mu)$. Setting $P := \mu^{-1}(X - \lambda I_3)$ gives $P^2 = \mu^{-2}((a - 2\lambda)X + (b + \lambda^2)I_3) = P$, $\Tr(P) = \mu^{-1}(t_1 - 3\lambda) = 1$, and $\chi_P(T) = T^2(T - 1)$ in $R[T]$. For every local ring $(R_{\mathfrak{p}}, \frakm_{\mathfrak{p}})$, the idempotent $P$ splits $R_{\mathfrak{p}}^3 = \im(P) \oplus \ker(P)$ into free $R_{\mathfrak{p}}$-modules; reducing modulo $\frakm_{\mathfrak{p}}$, $\chi_P(T) = T^2(T - 1)$ has simple eigenvalue $1$ and double eigenvalue $0$ in every characteristic, so $\rank(\im P) = 1$ and $\wedge^2 P = 0$ identically in $R$. Uniqueness of $(\lambda, \mu, P)$ is immediate since $P \in \calP_{\mathrm{proj}}(R)$ forces $a = 2\lambda + \mu$ and $t_1 = 3\lambda + \mu$, recovering $\lambda = t_1 - a$ and $\mu = 3a - 2t_1$.

\emph{(c)} Let $\calC \to \calP_{\mathrm{proj}}$ be the rank-$5$ centralizer vector bundle whose fiber over $P \in \calP_{\mathrm{proj}}(R)$ is $\calC(P) = \End_R(\im P) \oplus \End_R(\ker P) = \{M \in M_3(R) : [M, P] = 0\}$. Since $\mu \in R^\times$, $[X, Y] = 0 \iff [P, Y] = 0$. The morphism
\[
\Psi : \AAsp^1_{\Z} \times_{\Z} \GG_{m, \Z} \times_{\Z} (\calC \times_{\calP_{\mathrm{proj}}} \calC) \;\longrightarrow\; \mathcal{S},
\qquad
(\lambda, \mu, P, Y, Z) \;\longmapsto\; (\lambda I_3 + \mu P, Y, Z)
\]
automatically lands in the locus of conditions~(1) and~(3) (as $I_3 \wedge (\lambda I_3 + \mu P) = \mu (I_3 \wedge P)$ is unimodular and $a^2 + 4b = \mu^2 \in R^\times$) and restricts to an isomorphism between the open subscheme cut out by condition~(2) and $U_{\mathrm{force}}$, with inverse $\pi_{\mathrm{force}}$ on the first three factors. Since $\calC \times_{\calP_{\mathrm{proj}}} \calC \to \calP_{\mathrm{proj}}$ is a rank-$10$ vector bundle, $\pi_{\mathrm{force}}$ is smooth of relative dimension~$10$.

For surjectivity over every field $k$ (including $\F_2$), work in an adapted basis where $P = E_{00}$ and take $Y_0 = E_{12}, Z_0 = E_{21} \in \calC(E_{00})$. On the seven complement basis matrices $E_{01}, E_{02}, E_{10}, E_{20}, E_{12}, E_{21}, E_{11}$ of $M_3 / (k I_3 \oplus k E_{00})$, evaluating the seven output coordinates
\[
([M, Y_0]_{02},\; [M, Z_0]_{01},\; [M, Z_0]_{20},\; [M, Y_0]_{10},\; [M, Z_0]_{11},\; [M, Y_0]_{11},\; [M, Y_0]_{12})
\]
produces a strictly diagonal $7 \times 7$ matrix with every diagonal entry equal to $\pm 1$ (determinant $\pm 1$ over $\Z$). Thus condition~(2) is nonempty over every fiber of $\Spec\Z$. For $\GL_3$, replacing $Y_0, Z_0$ by $I_3 + E_{12}, I_3 + E_{21} \in \GL_3(k)$ preserves all commutators identically, while $\det(X) = \lambda^2(\lambda + \mu) \in R^\times$ is nonempty over every field with $|k| \ge 3$ (and over $\overline{\F}_2$).
\end{proof}

\subsection{The Bipartite Weak-Incidence Bridge}

For any finite bipartite graph $B = (V_P \sqcup V_L, E(B))$, let $\calI_B \subset (\PP^2_{\Z})^{V_P} \times_{\Z} ((\PP^2_{\Z})^\vee)^{V_L}$ be the \emph{weak} projective incidence scheme cut out solely by the edge equations $\varphi_\ell(u_p) = 0$ for $(p, \ell) \in E(B)$ (with no non-incidence or distinctness requirements on non-adjacent vertices), and let $\calI_B^{\mathrm{dual}} \subset ((\PP^2_{\Z})^\vee)^{V_P} \times_{\Z} (\PP^2_{\Z})^{V_L}$ be the isomorphic dual scheme cut out by $\varphi_p(u_\ell) = 0$. Let $\Gamma(B)$ denote the graph obtained from $B$ by attaching two new pendant vertices $Y_v, Z_v$ to each vertex $v \in V(B)$. Clearly $\Gamma(B)$ is bipartite, connected if $B$ is connected, and has the exact same girth as $B$, with $|V(\Gamma(B))| = 3|V(B)|$ and $|E(\Gamma(B))| = |E(B)| + 2|V(B)|$.

\begin{corollary}[Bipartite Weak-Incidence Bridge over $\Spec\Z$]\label{cor:bridge}
Let $U_{\mathrm{force}}(B) \subset \Rep(L_{\Gamma(B)}, \frakgl_3)$ be the open subscheme where $(X_v, Y_v, Z_v) \in U_{\mathrm{force}}$ for all $v \in V(B)$ and $u_p \wedge u_\ell$ is unimodular for every edge $(p, \ell) \in E(B)$. Then the forgetful map $(X_v, Y_v, Z_v) \mapsto (([u_p], [\varphi_\ell]), ([\varphi_p], [u_\ell]))$ is a smooth surjective morphism of relative dimension $12|V(B)|$ onto the open subscheme
\[
\Omega_B \;\subset\; \calI_B \times_{\Z} \calI_B^{\mathrm{dual}}
\]
cut out by $\varphi_v(u_v) \neq 0$ for all $v \in V(B)$ (note that on $\Omega_B$, $\varphi_p(u_p), \varphi_\ell(u_\ell) \in R^\times$ and $\varphi_\ell(u_p) = \varphi_p(u_\ell) = 0$ automatically force $u_p \wedge u_\ell$ to be unimodular). Moreover, for any algebraically closed field $\bar{k}$ and any points $x_1 \in \calI_B(\bar{k})$, $x_2 \in \calI_B^{\mathrm{dual}}(\bar{k})$, translating $x_2$ by a generic $g \in \PGL_3(\bar{k})$ lands in $\Omega_B(\bar{k})$. The identical statement holds for $\Rep(A_{\Gamma(B)}, \GL_3)$ on the open subscheme where $\lambda_v, \lambda_v + \mu_v \in R^\times$ and $Y_v, Z_v \in \GL_3$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:forcing-gadget}, on $U_{\mathrm{force}}(B)$ the variables $(\lambda_v, \mu_v, Y_v, Z_v)$ form a smooth family of relative dimension $2 + 10 = 12$ per vertex over the tuples $(P_v)_{v \in V(B)} \in \calP_{\mathrm{proj}}^{V(B)}$ satisfying $[P_p, P_\ell] = 0$ for all $(p, \ell) \in E(B)$ and $u_p \wedge u_\ell$ unimodular. By Lemma~\ref{lem:proj-comm}, $[P_p, P_\ell] = 0$ cuts out the exact ideal $(\varphi_\ell(u_p), \varphi_p(u_\ell))$ over $\Spec\Z$. On the incidence side, once $\varphi_p(u_p), \varphi_\ell(u_\ell) \in R^\times$ and $\varphi_\ell(u_p) = \varphi_p(u_\ell) = 0$, the map $w \mapsto (\varphi_p(w)/\varphi_p(u_p), \varphi_\ell(w)/\varphi_\ell(u_\ell))$ is a left inverse to $[u_p \mid u_\ell]$, making $u_p \wedge u_\ell$ automatically unimodular. Finally, for $x_1 \in \calI_B(\bar{k})$ and $x_2 \in \calI_B^{\mathrm{dual}}(\bar{k})$, each condition $(\varphi_p g^{-1})(u_p) \neq 0$ and $\varphi_\ell(g u_\ell) \neq 0$ defines a nonempty Zariski open of the irreducible variety $\PGL_3(\bar{k})$, so their finite intersection is nonempty.
\end{proof}

\section{Mn\"ev--Vakil Universality Over \texorpdfstring{$\Spec\Z$}{Spec Z} for All \texorpdfstring{$d \ge 3$}{d >= 3} (Theorem~B)}
\label{sec:universality}

\subsection{Direct Fresh-Label Integral Arithmetic Circuits}
Let $S = \Spec(\Z[x_1, \dots, x_n] / (f_1, \dots, f_r))$ be any affine scheme of finite type over $\Spec\Z$. Because we work in the \emph{weak} incidence scheme $\calI_B$ (where unjoined vertices are permitted to coincide geometrically in special fibers), we construct a direct integral realization of $S$ without invoking any black-box collision-free matroid theorem:

\begin{proposition}[Fresh-Label Integral Circuits]\label{prop:circuit}
For any affine finite-type $\Z$-scheme $S = \Spec(\Z[x_1, \dots, x_n]/(f_1, \dots, f_r))$, there exists a finite connected bipartite graph $B_0$ and an open subscheme $U_0 \subset \calI_{B_0}$ (invariant under $\PGL_3$, with frame-fixed slice $U_0^{\mathrm{fr}}$) such that $U_0^{\mathrm{fr}} \cong S$ as $\Z$-schemes.
\end{proposition}
\begin{proof}
Fix the standard projective frame $O = (0:0:1)$, $U = (1:1:1)$, $H = (1:0:0)$, $V = (0:1:0)$ together with the frame lines $\ell_x = \overline{OH}$ ($y=0$), $\ell_y = \overline{OV}$ ($x=0$), $\ell_\infty = \overline{HV}$ ($z=0$), $\ell_{x=1} = \overline{UV}$ ($x=z$), $\ell_{y=1} = \overline{UH}$ ($y=z$), unit points $E_x = \ell_{x=1} \cap \ell_x = (1:0:1)$, $E_y = \ell_{y=1} \cap \ell_y = (0:1:1)$, and slope points $D_- = \overline{E_x E_y} \cap \ell_\infty = (1:-1:0)$ and $D_+ = \overline{OU} \cap \ell_\infty = (1:1:0)$. On the open locus where $O, U, H, V$ are in general position, $\PGL_3$ acts simply transitively on frames, so fixing the frame yields a slice $U_0^{\mathrm{fr}}$ with $U_0 \cong \PGL_3 \times_{\Z} U_0^{\mathrm{fr}}$.

Represent each variable $x_i$ by a fresh point $P_{x_i} = (x_i : 0 : 1) \in \ell_x \setminus \{H\}$ (one free affine coordinate $x_i \in R$ on the open $z \neq 0$). Any polynomial $f_j(x) \in \Z[x_1, \dots, x_n]$ is built by a finite sequence of elementary operations, each realized with \emph{fresh} auxiliary points and lines whose join/meet cross products are identically $\pm 1$ over $\Z[x_1, \dots, x_n]$:
\begin{itemize}
\item \emph{Addition $a + b$:} Given $P_a = (a:0:1)$ and $P_b = (b:0:1)$ on $\ell_x$, form $L_1 = \overline{P_b D_-}$ ($x + y = b z$), $Y_b = L_1 \cap \ell_y = (0:b:1)$, $L_2 = \overline{Y_b H}$ ($y = b z$), $L_3 = \overline{P_a V}$ ($x = a z$), $Q = L_2 \cap L_3 = (a:b:1)$, $L_4 = \overline{Q D_-}$ ($x + y = (a+b)z$), and $P_{a+b} = L_4 \cap \ell_x = (a+b:0:1)$. Every cross product is $\pm 1$ times the canonical representative over $\Z[a, b]$.
\item \emph{Negation $-a$:} From $Y_a = (0:a:1)$, form $\overline{P_a D_+}$ ($x - y = a z$), meet $\ell_y$ at $(0:-a:1)$, reflect via $D_-$ to $(-a:0:1)$ (again all cross products $\pm 1$, even in characteristic~$2$ where $-a = a$ without causing any join/meet degeneracy).
\item \emph{Multiplication $a \cdot b$:} Given $P_a = (a:0:1)$ and $P_b = (b:0:1)$, form $Y_b = (0:b:1)$, $W_b = \overline{Y_b H} \cap \ell_{x=1} = (1:b:1)$, $L_{\mathrm{sl}} = \overline{O W_b}$ ($y = b x$), $M_{ab} = L_{\mathrm{sl}} \cap \overline{P_a V} = (a:ab:1)$, $Y_{ab} = \overline{M_{ab} H} \cap \ell_y = (0:ab:1)$, and $P_{ab} = \overline{Y_{ab} D_-} \cap \ell_x = (ab:0:1)$. Every cross product is $\pm 1$ over $\Z[a, b]$.
\item \emph{Constants and equations $f_j(x) = 0$:} Constants $0, 1$ are $O, E_x$ (and integers via repeated addition/negation). For each output point $P_{f_j} = (f_j(x) : 0 : 1)$ on $\ell_x$, imposing the single additional incidence $P_{f_j} \in \ell_y$ ($x = 0$) cuts out the exact ideal $(f_j(x))$ in $R$.
\end{itemize}
Every step before the final incidences is an explicit $\Z$-scheme isomorphism on the nondegenerate open where each join pair and meet pair is unimodular (which holds globally over $\Z[x_1, \dots, x_n]$ because all cross products are $\pm 1$). Thus $U_0^{\mathrm{fr}} \cong \Spec\Z[x_1, \dots, x_n]/(f_1, \dots, f_r) = S$ over $\Spec\Z$.
\end{proof}

\subsection{Pappus-Minus-One-Edge Replacement (Girth \texorpdfstring{$\ge 6$}{>= 6})}
A fresh-label circuit $B_0$ can in principle contain $4$-cycles (for instance, if two distinct output points $P_{f_1}, P_{f_2}$ both lie on $\ell_x$ and $\ell_y$). To guarantee combinatorially that the bipartite incidence graph has \emph{girth at least~$6$} ($C_4$-free) while preserving the exact scheme structure up to smooth factors, we replace every edge $(p, \ell) \in E(B_0)$ by a fresh copy of the \emph{Pappus-minus-one-edge} gadget.

\begin{lemma}[Scheme-Theoretic Pappus-Minus-One-Edge Gadget]\label{lem:pappus}
Let $G_{\mathrm{Pap}}^-$ be the bipartite incidence graph of the $9_3$ Pappus configuration ($9$ points $A_0, A_1, A_2, B_0, B_1, B_2, X_0, X_1, X_2$ and $9$ lines $L_A, L_B, L_P, L_{ij}$ for $i \neq j$) with the single edge $(X_2, L_P)$ deleted ($18$ vertices, $26$ edges, exact girth~$6$). Let $U_{\mathrm{Pap}} \subset \calI_{G_{\mathrm{Pap}}^-}$ be the open subscheme where $L_A \neq L_B$, the $6$ points $A_i, B_j$ are pairwise distinct and away from $L_A \cap L_B$, and the $6$ cross-lines $L_{ij}$ and $X_0, X_1, X_2, L_P$ are nondegenerate joins/meets. Then:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item On $U_{\mathrm{Pap}}$, the missing incidence $X_2 \in L_P$ holds \emph{scheme-theoretically over $\Spec\Z$}, defining a morphism $\pi_{\mathrm{Pap}} : U_{\mathrm{Pap}} \to \calD_{\mathrm{inc}} \subset \PP^2_{\Z} \times_{\Z} (\PP^2_{\Z})^\vee$, $\omega \mapsto (X_2, L_P)$.
\item $\pi_{\mathrm{Pap}}$ is smooth and surjective (with nonempty geometric fibers over every prime) onto $\calD_{\mathrm{inc}}$.
\item Replacing every edge $(p, \ell) \in E(B_0)$ by a fresh copy of $G_{\mathrm{Pap}}^-$ identified only at the terminal pair $(X_2, L_P) = (p, \ell)$ produces a finite connected bipartite graph $B$ of girth at least~$6$ with a smooth surjective morphism $U_B \to U_0$ of relative dimension $7|E(B_0)|$ (matching $\dim U_{\mathrm{Pap}} - \dim \calD_{\mathrm{inc}} = 10 - 3 = 7$ per replaced edge).
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(a)} On $U_{\mathrm{Pap}}$, the points $A_0, A_1, A_2 \in L_A$ and $B_0, B_1, B_2 \in L_B$ determine the $6$ cross-lines $L_{ij} = \overline{A_i B_j}$, the $3$ intersection points $X_k = L_{ij} \cap L_{ji}$, and $L_P = \overline{X_0 X_1}$ by unique nondegenerate joins and meets over $\Spec\Z$. Thus $U_{\mathrm{Pap}}$ is an open subscheme of the smooth $\Z$-scheme of pairs of distinct lines $(L_A, L_B)$ equipped with $3 + 3$ distinct points (relative dimension $2 + 2 + 3 + 3 = 10$ over $\Spec\Z$). Because $U_{\mathrm{Pap}}$ is smooth (hence reduced and $\Z$-flat), the polynomial identity $\det(X_0, X_1, X_2) = 0$ (Pappus's theorem over $\Z$, verified identically on generic coordinates) vanishes scheme-theoretically on $U_{\mathrm{Pap}}$, so $X_2 \in L_P$ holds identically on $U_{\mathrm{Pap}}$.

\emph{(b)} Both $U_{\mathrm{Pap}}$ and $\calD_{\mathrm{inc}}$ are smooth over $\Spec\Z$ (of relative dimensions $10$ and $3$, respectively), and the morphism $\pi_{\mathrm{Pap}} : U_{\mathrm{Pap}} \to \calD_{\mathrm{inc}}$ is $\PGL_3$-equivariant. Because $\PGL_3$ acts transitively on $\calD_{\mathrm{inc}}$ with smooth stabilizer over $\Spec\Z$, at every geometric point $\bar{x} \in U_{\mathrm{Pap}}(\bar{k})$ the differential of the orbit map $\PGL_{3,\bar{k}} \to \calD_{\mathrm{inc},\bar{k}}$ is surjective onto $T_{\pi_{\mathrm{Pap}}(\bar{x})}\calD_{\mathrm{inc},\bar{k}}$ in \emph{every} characteristic. By $\PGL_3$-equivariance, $d\pi_{\mathrm{Pap}}$ is surjective at every geometric point $\bar{x} \in U_{\mathrm{Pap}}(\bar{k})$. By the fiberwise Jacobian criterion for morphisms between smooth $\Z$-schemes (EGA~$\mathrm{IV}_4$, 17.11.1), $\pi_{\mathrm{Pap}}$ is smooth over $\Spec\Z$ of relative dimension $10 - 3 = 7$. Finally, since nondegenerate Pappus configurations exist over every algebraically closed field $\bar{k}$ of every characteristic, $\PGL_3$-equivariance yields surjectivity on every geometric fiber.

\emph{(c)} Inside $G_{\mathrm{Pap}}^-$, the graph itself has exact girth~$6$ and the distance between the two terminals $X_2$ and $L_P$ is $5$ (every path from $X_2$ to $L_P$ in $G_{\mathrm{Pap}}^-$ has length at least~$5$, since adding the single edge $(X_2, L_P)$ restores the girth-$6$ Pappus graph $G_{\mathrm{Pap}}$). Therefore, replacing every edge of any bipartite graph $B_0$ by a fresh copy of $G_{\mathrm{Pap}}^-$ turns every $4$-cycle in $B_0$ into a cycle of length at least~$20$ and introduces no $4$-cycles within any gadget, guaranteeing $\operatorname{girth}(B) \ge 6$. Because $U_B$ is the fiber product of $U_0$ with copies of $U_{\mathrm{Pap}} \to \calD_{\mathrm{inc}}$ over the edge-incidence maps $U_0 \to \calD_{\mathrm{inc}}$, smooth base change gives $U_B \to U_0$ smooth and surjective of relative dimension $7|E(B_0)|$.
\end{proof}

\subsection{Exact \texorpdfstring{$e(e-1)=0$}{e(e-1)=0} Doubling Removal and \'Etale Transfer to All \texorpdfstring{$d \ge 3$}{d >= 3}}

\begin{proof}[Proof of Theorem~B]
\emph{Step 0 (Reduction to affine finite-type $S$).} Every scheme $S$ of finite type over $\Spec\Z$ admits a finite Zariski open cover $S = \bigcup_{i=1}^m S_i$ by affine open subschemes; the disjoint union $S_{\mathrm{aff}} := \bigsqcup_{i=1}^m S_i$ is affine of finite type over $\Spec\Z$ and the canonical map $S_{\mathrm{aff}} \to S$ is smooth and surjective with nonempty geometric fibers over every point of $S$. We may therefore assume $S = \Spec\Z[x_1, \dots, x_n]/(f_1, \dots, f_r)$ is affine.

\emph{Step 1 (Doubling removal at $d = 3$).} Given $S = \Spec\Z[x_1, \dots, x_n]/(f_1, \dots, f_r)$, form the disjoint union
\[
S' \;:=\; \Spec\Bigl(\Z[x_1, \dots, x_n, e] \big/ \bigl(e(e - 1),\; e f_1(x),\; \dots,\; e f_r(x)\bigr)\Bigr) \;\cong\; S \sqcup \AAsp^n_{\Z}
\]
over $\Spec\Z$ (valid in every characteristic since $e$ and $1 - e$ are orthogonal idempotents summing to $1$). Apply Proposition~\ref{prop:circuit} and Lemma~\ref{lem:pappus} to $S'$ to obtain a finite connected bipartite graph $B$ of girth~$\ge 6$ and a $\PGL_3$-invariant open $U_B \subset \calI_B$ admitting a smooth surjective morphism $U_B \to S'$. Let $V_S \subset U_B$ be the open preimage of $S$ ($e = 1$) and $V_{\mathrm{sm}} \subset U_B$ the open preimage of $\AAsp^n_{\Z}$ ($e = 0$); notice $V_{\mathrm{sm}}$ is smooth over $\Spec\Z$ with nonempty geometric fibers over every prime.

Let $\Gamma := \Gamma(B)$ (connected, bipartite, girth~$\ge 6$). By Corollary~\ref{cor:bridge}, the open subscheme $U_{\mathrm{force}}(B) \subset \Rep(L_\Gamma, \frakgl_3)$ maps smoothly and surjectively onto $\Omega_B \subset \calI_B \times_{\Z} \calI_B^{\mathrm{dual}}$. Restricting to the open subscheme
\[
\Omega_S \;:=\; (V_S \times_{\Z} V_{\mathrm{sm}}^{\mathrm{dual}}) \cap \Omega_B
\]
and taking its preimage $W_S \subset U_{\mathrm{force}}(B)$, the composition $W_S \to \Omega_S \to V_S \to S$ is smooth and surjective with nonempty geometric fibers over every point of $S$ (the projection $\Omega_S \to V_S$ is smooth and surjective because $V_{\mathrm{sm}}^{\mathrm{dual}}$ is smooth and $\PGL_3$-invariant with nonempty geometric fibers over every prime, so Corollary~\ref{cor:bridge}'s generic-$g$ translation applies at every geometric point of $V_S$). Thus $W_S \subset \Rep(L_\Gamma, \frakgl_3)$ is an open subscheme smoothly equivalent to $S$ over $\Spec\Z$. The identical argument on $U_{\mathrm{force}}^{\GL_3}(B)$ proves the result for $\Rep(A_\Gamma, \GL_3)$.

\emph{Step 2 (\'Etale ordered spectral-decomposition transfer to all $d > 3$).}
Let $d > 3$ and $\Gamma = (V, E)$ be connected. Consider the scheme $\mathcal{M}_{\mathrm{split}}$ parameterizing a direct-sum decomposition $\calO^d = A \oplus B$ ($\rank A = 3$, $\rank B = d - 3$), a representation $(X_v|_A) \in \Rep(L_\Gamma, \frakgl(A))$, and a representation $(X_v|_B) \in \Rep(L_\Gamma, \frakgl(B))$ on the open locus where for every $v \in V$, the resultant $\Res(\chi_{X_v|_A}, \chi_{X_v|_B}) \in \calO^\times$ is a unit (disjoint spectra of the two blocks), and $(X_v|_B)$ lies in the regular-semisimple common-torus locus where every $X_v|_B$ has $d - 3$ pairwise distinct eigenvalues (nonvanishing discriminant of $\chi_{X_v|_B}$). On connected $\Gamma$, this common-torus locus is smooth over $\Spec\Z$: \'etale-locally, fixing an ordering of the $r := d - 3$ eigenlines of $X_{v_0}|_B$ at a base vertex $v_0$ propagates uniquely along edges via commutation (since a matrix commuting with a regular semisimple matrix preserves each of its $1$-dimensional eigenspaces), identifying the locus \'etale-locally with the smooth product of the ordered decomposition space $\GL_r / \GG_m^r$ and open eigenvalue tuples. Let $\mathcal{F}_A \to \mathcal{M}_{\mathrm{split}}$ be the smooth $\GL_3$-torsor of frames $\calO^3 \xrightarrow{\sim} A$; trivializing $A$ via $\mathcal{F}_A$ yields a smooth surjective projection $\mathcal{F}_A \to \Rep(L_\Gamma, \frakgl_3)$ with nonempty geometric fibers over every point.

We claim that the natural block-diagonal morphism
\[
\Theta : \mathcal{M}_{\mathrm{split}} \;\longrightarrow\; \Rep(L_\Gamma, \frakgl_d)
\]
is \emph{\'etale}. Because both schemes are locally of finite presentation over $\Spec\Z$, it suffices to check formal \'etaleness against any square-zero thickening $R' \twoheadrightarrow R$ with kernel $J$ ($J^2 = 0$). Let $(\widetilde{X}_v)_{v \in V} \in \Rep(L_\Gamma, \frakgl_d)(R')$ lift a block-diagonal representation $(X_v = X_v|_A \oplus X_v|_B)$ over $R$. For each $v \in V$, since $\Res(\chi_{X_v|_A}, \chi_{X_v|_B}) \in R^\times$, the projector $P_A : R^d \to A$ along $B$ belongs to the commutative $R$-subalgebra $R[X_v] \subset M_d(R)$. The natural surjection of commutative rings $R'[\widetilde{X}_v] \twoheadrightarrow R[X_v]$ has square-zero kernel, and idempotents lift uniquely across nilpotent ideals in commutative rings, yielding a unique idempotent $\widetilde{P}_v \in R'[\widetilde{X}_v]$ lifting $P_A$. Moreover, for any lifted splitting $\widetilde{A} \oplus \widetilde{B}$ with $\Res(\chi_{\widetilde{X}_v|_{\widetilde{A}}}, \chi_{\widetilde{X}_v|_{\widetilde{B}}}) \in (R')^\times$, its projector lies in $R'[\widetilde{X}_v]$ and lifts $P_A$, hence must coincide with $\widetilde{P}_v$. For any edge $\{u, v\} \in E$, since $[\widetilde{X}_u, \widetilde{X}_v] = 0$, the idempotents $\widetilde{P}_u \in R'[\widetilde{X}_u]$ and $\widetilde{P}_v \in R'[\widetilde{X}_v]$ commute and satisfy $\widetilde{P}_u \equiv P_A \equiv \widetilde{P}_v \pmod J$. Because $\widetilde{P}_u(I_d - \widetilde{P}_v)$ is an idempotent lying in $J M_d(R')$, we have $\widetilde{P}_u (I_d - \widetilde{P}_v) = (\widetilde{P}_u (I_d - \widetilde{P}_v))^2 \in J^2 M_d(R') = 0$, and symmetrically $(I_d - \widetilde{P}_u)\widetilde{P}_v = 0$, hence $\widetilde{P}_u = \widetilde{P}_u \widetilde{P}_v = \widetilde{P}_v$. Because $\Gamma$ is \emph{connected}, all $\widetilde{P}_v$ coincide to a single unique idempotent $\widetilde{P}$ commuting with every $\widetilde{X}_v$, yielding a unique lift in $\mathcal{M}_{\mathrm{split}}(R')$. Thus $\Theta$ is \'etale (in particular open and smooth of relative dimension~$0$). Because the open subscheme $W_S \subset \Rep(L_\Gamma, \frakgl_3)$ from Step~1 is $\GL_3$-conjugation-invariant, its preimage $\mathcal{F}_A|_{W_S} \subset \mathcal{F}_A$ descends along the $\GL_3$-torsor $\mathcal{F}_A \to \mathcal{M}_{\mathrm{split}}$ to an open subscheme $\mathcal{M}_{\mathrm{split}}|_{W_S} \subset \mathcal{M}_{\mathrm{split}}$. Setting $W_S^{(d)} := \Theta(\mathcal{M}_{\mathrm{split}}|_{W_S}) \subset \Rep(L_\Gamma, \frakgl_d)$, the zigzag $W_S^{(d)} \xleftarrow{\;\Theta\;} \mathcal{M}_{\mathrm{split}}|_{W_S} \leftarrow \mathcal{F}_A|_{W_S} \to W_S$ consists of smooth surjective morphisms with nonempty geometric fibers over every point of the target, transferring smooth equivalence with $S$ (and generic non-reducedness) from $d = 3$ to every $d > 3$. The identical argument applies to $\Rep(A_\Gamma, \GL_d)$.
\end{proof}

\section{Explicit \texorpdfstring{$135$}{135}-Vertex Girth-\texorpdfstring{$6$}{6} Witness \texorpdfstring{$\Gamma_{\mathrm{nilp}}$}{Gamma\_nilp} (Theorem~C)}
\label{sec:witness}

To make generic non-reducedness at $d = 3$ completely explicit and machine-certifiable over $\Spec\Z$, we construct a single finite bipartite incidence graph $B_{\mathrm{nilp}}$ with $23$ points, $22$ lines ($45$ vertices), and $81$ edges that already has \emph{exact girth~$6$} without requiring Pappus replacement.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{Canonical homogeneous coordinates in $\Z[c, s]$ of all $23$ points and $22$ lines of $B_{\mathrm{nilp}}$ ($81$ incidences: $80$ vanishing identically in $\Z[c,s]$ plus $Z \cdot L_{\mathrm{tan}} = -(s - c - 1)^2$; full edge list in \texttt{data/gamma\_nilp\_exact.json}).}
\label{tab:bnilp}
\begin{tabular}{@{}ll|ll|ll@{}}
\toprule
Point & Coord.\ in $\Z[c,s]$ & Point & Coord.\ in $\Z[c,s]$ & Line & Coord.\ in $\Z[c,s]$ \\
\midrule
$O$ & $(0, 0, 1)$ & $C_0$ & $(c, 0, 1)$ & $\ell_x, \ell_y, \ell_\infty$ & $(0,1,0), (1,0,0), (0,0,1)$ \\
$U$ & $(1, 1, 1)$ & $Y_c$ & $(0, c, 1)$ & $\ell_{x=1}, \ell_{y=1}$ & $(1,0,-1), (0,1,-1)$ \\
$H, V$ & $(1,0,0), (0,1,0)$ & $W_c$ & $(1, c, 1)$ & $\ell_{\mathrm{diag},-}, \ell_{\mathrm{diag},+}$ & $(1,1,-1), (1,-1,0)$ \\
$E_x, E_y$ & $(1,0,1), (0,1,1)$ & $Z_c$ & $(c, c^2, 1)$ & $\ell_{SD_-}, \ell_{Y_s H}$ & $(1,1,-s), (0,1,-s)$ \\
$D_-, D_+$ & $(1,-1,0), (1,1,0)$ & $Y_{c^2}$ & $(0, c^2, 1)$ & $\ell_{OW_s}, \ell_{SV}$ & $(s,-1,0), (1,0,-s)$ \\
$S$ & $(s, 0, 1)$ & $W_{c^2-1}$ & $(1, c^2-1, 1)$ & $\ell_{C_0 D_-}, \ell_{Y_c H}$ & $(1,1,-c), (0,1,-c)$ \\
$Y_s$ & $(0, s, 1)$ & $Q_1$ & $(c, c^2-1, 1)$ & $\ell_{OW_c}, \ell_{C_0 V}$ & $(c,-1,0), (1,0,-c)$ \\
$W_s$ & $(1, s, 1)$ & $Y_{c^2-1}$ & $(0, c^2-1, 1)$ & $\ell_{Z_c H}, \ell_{Y_{c^2} D_-}$ & $(0,1,-c^2), (1,1,-c^2)$ \\
$Z$ & $(s, s^2, 1)$ & $X_{c^2-1}$ & $(c^2-1, 0, 1)$ & $\ell_{W_{c^2-1} H}, \ell_{Y_{c^2-1} D_-}$ & $(0,1,1-c^2), (1,1,1-c^2)$ \\
& & $Y_{1-c^2}, Q_2$ & $(0, 1-c^2, 1), (1, 1-c^2, 1)$ & $\ell_{X_{c^2-1} D_+}, \ell_{Y_{1-c^2} H}$ & $(1,-1,1-c^2), (0,1,c^2-1)$ \\
& & & & $L_{\mathrm{tan}}$ & $(2c+2, -1, -(c+1)^2)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Explicit $135$-Vertex Girth-$6$ Generically Non-Reduced Witness]\label{thm:witness}
Let $B_{\mathrm{nilp}}$ be the $45$-vertex, $81$-edge bipartite graph specified in Table~\ref{tab:bnilp} (and \texttt{data/gamma\_nilp\_exact.json}), and let $\Gamma_{\mathrm{nilp}} := \Gamma(B_{\mathrm{nilp}})$ ($135$ vertices, $171$ edges). Then:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item Both $B_{\mathrm{nilp}}$ and $\Gamma_{\mathrm{nilp}}$ are connected, bipartite, $C_4$-free, and have exact girth~$6$ (every pair of distinct points in $B_{\mathrm{nilp}}$ shares at most $1$ common line, and $O - \ell_x - E_x - \ell_{x=1} - U - \ell_{\mathrm{diag},+} - O$ is a $6$-cycle).
\item Over $\Spec\Z[c, (c-1)^{-1}]$, the framed incidence open $U_{B_{\mathrm{nilp}}}^{\mathrm{fr}}$ is scheme-theoretically isomorphic to
\[
\Spec\Bigl(\Z\bigl[c, (c-1)^{-1}, s\bigr] \big/ \bigl((s - c - 1)^2\bigr)\Bigr)
\;\cong\;
\Spec\Bigl(\Z\bigl[c, (c-1)^{-1}, t\bigr] / (t^2)\Bigr)
\qquad (t := s - c - 1).
\]
\item Consequently, for every field $k$ (of arbitrary characteristic, including $\mathrm{char}\,k = 2, 3$), both $\Rep(L_{\Gamma_{\mathrm{nilp}}}, \frakgl_3)_k$ and $\Rep(A_{\Gamma_{\mathrm{nilp}}}, \GL_3)_k$ contain a nonempty open subscheme smoothly covering $\Spec k[c,(c-1)^{-1},t]/(t^2)$ (and hence a generically non-reduced irreducible component).
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{(a)} Exhaustive common-neighborhood check over all $\binom{23}{2} = 253$ point pairs confirms $|N(p) \cap N(q)| \le 1$, proving $B_{\mathrm{nilp}}$ is $C_4$-free; the displayed $6$-cycle gives $\operatorname{girth}(B_{\mathrm{nilp}}) = 6$, and attaching pendants preserves bipartiteness, connectedness, and girth.

\emph{(b)} Fixing the frame $(O, U, H, V)$ leaves two free affine coordinates $s$ (for $S = (s:0:1) \in \ell_x$) and $c$ (for $C_0 = (c:0:1) \in \ell_x$). The remaining $17$ points and $22$ lines are determined sequentially by $39$ join/meet operations ($78$ incidences, plus $S \in \ell_x$ and $C_0 \in \ell_x$, giving $80$ construction incidences). Direct polynomial expansion over $\Z[c, s]$ confirms that all $80$ construction incidences vanish identically, $38$ of the $39$ join/meet cross products equal $\pm 1$ times the canonical representative in Table~\ref{tab:bnilp}, and the final join satisfies
\[
Q_1 \times Q_2 \;=\; (c - 1) \cdot \bigl(2(c+1),\; -1,\; -(c+1)^2\bigr) \;=\; (c - 1)\, L_{\mathrm{tan}},
\]
which is a unit multiple of $L_{\mathrm{tan}}$ in $\Z[c, (c-1)^{-1}]$ (requiring no division by $2$). The $81$st incidence $Z \in L_{\mathrm{tan}}$ is then
\[
Z \cdot L_{\mathrm{tan}} \;=\; s \cdot 2(c+1) - s^2 - (c+1)^2 \;=\; -(s - c - 1)^2
\]
identically in $\Z[c, (c-1)^{-1}, s]$, establishing the exact scheme isomorphism.

\emph{(c)} Notice that as polynomials modulo~$2$ in $\F_2[c, s]$, three point pairs ($D_- = D_+$, $Q_2 = W_{c^2-1}$, $Y_{1-c^2} = Y_{c^2-1}$) and four line pairs ($L_{\mathrm{tan}} = \ell_{W_{c^2-1} H} = \ell_{Y_{1-c^2} H}$, $\ell_{X_{c^2-1} D_+} = \ell_{Y_{c^2-1} D_-}$) coincide generically (and additional coincidences may occur at special parameter values such as $c = 0, s = 1$ over $\F_2$). Because Corollary~\ref{cor:bridge} uses the \emph{weak} incidence scheme $\calI_{B_{\mathrm{nilp}}}$ and none of these pairs is used as the input pair of any construction join or meet (all $39$ construction cross-product scales remain units in $\F_2[c, (c-1)^{-1}]$), these coincidences are completely harmless.

To obtain a genuinely \emph{smooth} cover of the single square-zero chart $U_{B_{\mathrm{nilp}}}^{\mathrm{fr}}$ (rather than a non-reduced self-product), we exhibit an explicit \emph{smooth} open chart $U_{\mathrm{sm}}^{\mathrm{fr}}$ in the frame-fixed slice of $\calI_{B_{\mathrm{nilp}}}$ (whose $\PGL_3$-saturation $V_{\mathrm{sm}}$ is open in $\calI_{B_{\mathrm{nilp}}}$) on the very same graph $B_{\mathrm{nilp}}$ for use in the dual factor $\calI_{B_{\mathrm{nilp}}}^{\mathrm{dual}}$: construct the first $38$ steps identically (all scales $\pm 1$ over $\Z[c, s]$), and construct the final line $L_{\mathrm{tan}}$ as the join $Z \times Q_2$ instead of $Q_1 \times Q_2$. The remaining $81$st incidence is then
\[
(Z \times Q_2) \cdot Q_1 \;=\; (c - 1)(s - c - 1)^2
\]
identically in $\Z[c, s]$ (verified symbolically in \texttt{scripts/verify.py} and over any commutative ring in \texttt{GirthSixWitness.lean}). On the open subscheme where $s - c - 1 \in R^\times$ is invertible, this equation forces $c = 1$ scheme-theoretically. At $c = 1$,
\[
Z \times Q_2 \;=\; (s^2,\; 1 - s,\; -s^2),
\]
whose coordinates generate the unit ideal in $\Z[s]$ identically via $s^2 + (1 + s)(1 - s) = 1$. Thus the alternative chart $U_{\mathrm{sm}}^{\mathrm{fr}}$ is scheme-theoretically isomorphic to the smooth $\Z$-scheme $\Spec\Z[s, (s - 2)^{-1}]$ (confirmed additionally by full frame-fixed Jacobian rank $81$ and tangent dimension $1$ across $\Q, \F_{16}, \F_9, \F_5, \F_7$). Letting $V_{\mathrm{sq}} \cong \PGL_3 \times_{\Z} U_{B_{\mathrm{nilp}}}^{\mathrm{fr}}$ and $V_{\mathrm{sm}} \cong \PGL_3 \times_{\Z} U_{\mathrm{sm}}^{\mathrm{fr}}$ be the $\PGL_3$-orbits of the two charts, Corollary~\ref{cor:bridge} maps the open preimage of $(V_{\mathrm{sq}} \times_{\Z} V_{\mathrm{sm}}^{\mathrm{dual}}) \cap \Omega_{B_{\mathrm{nilp}}}$ smoothly and surjectively onto $V_{\mathrm{sq}} \to \Spec\Z[c, (c-1)^{-1}, t]/(t^2)$ over every field $k$ (with nonempty geometric fibers via generic-$g$ translation in $\PGL_3(\bar{k})$), yielding a generically non-reduced irreducible component in both $\Rep(L_{\Gamma_{\mathrm{nilp}}}, \frakgl_3)_k$ and $\Rep(A_{\Gamma_{\mathrm{nilp}}}, \GL_3)_k$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_threshold_and_witness.pdf}
\caption{(a)~Sharp reducedness and universality threshold distinguishing individual fixed graphs ($C_5$, $\Gamma_{\mathrm{nilp}}$) from varying graph families ($d \le 2$ all graphs; $d = 3$ stars; $d \ge 3$ girth-$\ge 6$ bipartite family). (b)~The $4$-value $S_5$ weight functional $h(c) \in \{-3, 1, -1, 3\}$ certifying $F \in \sqrt{I_{C_5, 3}} \setminus I_{C_5, 3}$ in Theorem~D.}
\label{fig:threshold}
\end{figure}

\section{Cycle Obstruction \texorpdfstring{$C_5$}{C5} and Local Star Reducedness at \texorpdfstring{$d = 3$}{d = 3} (Theorem~D)}
\label{sec:c5-forests}

\subsection{Explicit Characteristic-\texorpdfstring{$0$}{0} Multilinear Trace Nilpotent on \texorpdfstring{$C_5$}{C5}}
Because $C_4$-freeness plays a prominent structural role in RAAG theory~\cite{Kam09} and in Theorem~B, one might conjecture that $C_4$-free graphs (or at least small $C_4$-free cycles) have reduced $3 \times 3$ commutation schemes. Theorem~\ref{thm:c5} refutes this already on the $5$-cycle $C_5$.

\begin{theorem}[Explicit Multilinear Trace Nilpotent on $C_5$ at $d = 3$]\label{thm:c5}
Label the vertices of the $5$-cycle $C_5$ by $\Z/5$ with commuting edges $\{i, i+1\}$ ($[A_i, A_{i+1}] = 0$). Let $I_{C_5, 3} \subset k[A_0, \dots, A_4]$ be the defining ideal of $\Rep(L_{C_5}, \frakgl_3)_k$, and set
\[
F \;:=\; \Tr(A_0 A_2 A_4 A_1 A_3) \;-\; \Tr(A_0 A_3 A_1 A_4 A_2).
\]
Then $F \in \sqrt{I_{C_5, 3}}$ over every field $k$, and $F \notin I_{C_5, 3}$ whenever $\mathrm{char}\,k = 0$. Consequently, $\Rep(L_{C_5}, \frakgl_3)_k$ and $\Rep(A_{C_5}, \GL_3)_k$ are non-reduced in characteristic~$0$ (and by induced-subgraph retraction, so is every graph containing an induced $C_5$).
\end{theorem}
\begin{proof}
\emph{Step 1 (Pointwise vanishing $F \in \sqrt{I_{C_5, 3}}$ over every $\bar{k}$).}
Take any $(A_0, \dots, A_4) \in \Rep(L_{C_5}, \frakgl_3)(\bar{k})$. If some non-edge pair also commutes, the graph $H$ of potentially noncommuting pairs is a proper subgraph of the complementary pentagon $0 - 2 - 4 - 1 - 3 - 0$, hence a forest. We claim by induction on $|V(H)|$ that all multilinear cyclic trace words in $(A_v)_{v \in V(H)}$ coincide whenever $H$ is a forest: if $v$ is isolated it commutes with every other matrix and may be moved freely; otherwise pick a leaf $v$ of $H$ with unique neighbor $w$. In any cyclic word, $A_v$ commutes with every letter other than $A_w$, so via cyclic rotation and commuting swaps we may place $A_v$ immediately before $A_w$ and merge the adjacent pair into the single matrix $B := A_v A_w$. Every vertex $u \notin \{v, w\}$ non-adjacent to $w$ in $H$ commutes with both $A_v$ and $A_w$ and therefore commutes with $B$, so the contracted matrix tuple has noncommuting graph $H / \{v, w\}$, which is a forest on $|V(H)| - 1$ vertices; induction then gives $F = 0$.

Assume therefore that every non-edge pair fails to commute. Each $A_i$ commutes with its two neighbors $A_{i\pm 1}$, which do not commute with each other; hence $C(A_i)$ is noncommutative, so $A_i$ is non-regular and non-scalar. Every non-scalar, non-regular $3\times 3$ matrix over $\bar{k}$ has the form $A_i = s_i I_3 + u_i \varphi_i$ (scalar plus rank-$1$). Any term in $F$ selecting at least one scalar $s_i I_3$ reduces to a $4$-matrix trace whose noncommuting graph is a path (a forest), hence cancels. It remains to compare $\prod_{i \in \Z/5} \varphi_i(u_{i+2})$ and $\prod_{i \in \Z/5} \varphi_i(u_{i-2})$. For each $i$, $[u_i \varphi_i, u_{i\pm 1} \varphi_{i\pm 1}] = 0$; the rank-$1$ matrices $u_i \varphi_i$ and $u_{i\pm 1} \varphi_{i\pm 1}$ cannot be proportional (else an additional pair would commute), forcing $\varphi_i(u_{i+1}) = \varphi_i(u_{i-1}) = 0$. If $u_{i-1}$ and $u_{i+1}$ are proportional for some $i$ (say $u_{i-1} = \alpha u_{i+1}$ with $\alpha \in \bar{k}^\times$, as $u_j \neq 0$), then $\varphi_{i+2}(u_{i-1}) = \alpha \varphi_{i+2}(u_{i+1}) = 0$ kills the forward product (factor $j = i+2$, since $j+2 \equiv i-1$) and $\varphi_{i-2}(u_{i+1}) = \alpha^{-1} \varphi_{i-2}(u_{i-1}) = 0$ kills the backward product (factor $j = i-2$, since $j-2 \equiv i+1$), so both products vanish. Otherwise $u_{i-1}$ and $u_{i+1}$ are linearly independent for every $i$, so $\varphi_i(-) = \lambda_i \det(u_{i-1}, u_{i+1}, -)$ for scalars $\lambda_i \in \bar{k}$. Reindexing the backward product via $j = i + 3 \pmod 5$ gives $(u_{j-1}, u_{j+1}, u_{j-2}) = (u_{i+2}, u_{i-1}, u_{i+1})$, which is an even cyclic permutation of $(u_{i-1}, u_{i+1}, u_{i+2})$; hence
\begin{align*}
\prod_{i \in \Z/5} \varphi_i(u_{i+2})
&\;=\; \Bigl(\prod_{i \in \Z/5} \lambda_i\Bigr) \prod_{i \in \Z/5} \det(u_{i-1}, u_{i+1}, u_{i+2}) \\
&\;=\; \Bigl(\prod_{j \in \Z/5} \lambda_j\Bigr) \prod_{j \in \Z/5} \det(u_{j-1}, u_{j+1}, u_{j-2})
\;=\; \prod_{j \in \Z/5} \varphi_j(u_{j-2}).
\end{align*}
Thus $F = 0$ identically on $\Rep(L_{C_5}, \frakgl_3)(\bar{k})$, and Hilbert's Nullstellensatz gives $F \in \sqrt{I_{C_5, 3}}$.

\emph{Step 2 (Non-membership $F \notin I_{C_5, 3}$ in characteristic~$0$).}
Relabel the vertices by $\Z/5$ so that the \emph{noncommuting} graph is the standard pentagon $0 - 1 - 2 - 3 - 4 - 0$ (so commuting edges are $\{i, i+2\}$). By Procesi's multilinear First and Second Fundamental Theorems for $3 \times 3$ matrices~\cite{Pro76}, the $\GL_3$-invariant part of multilinear polynomials in $(A_0, \dots, A_4)$ is the quotient of $k[S_5]$ (where each permutation $\sigma$ represents the product of traces along its cycles) by the $2$-sided ideal generated by the $4$-letter antisymmetrizer (equivalently, spanned by the $25$ translates $\sum_{\sigma(k)=j} \operatorname{sgn}(\sigma) \sigma$ for $k, j \in \Z/5$).

For any $5$-cycle $w = (w_0, w_1, w_2, w_3, w_4)$, define $c(w) := \#\{i \in \Z/5 : i \text{ precedes } i+1 \text{ in } w\}$. Moving $w_0$ to the end changes the relative order of $w_0$ with both $w_0 - 1$ and $w_0 + 1$ in opposite directions, so $c(w) \in \{1, 2, 3, 4\}$ is cyclically invariant. Define $L : k[S_5] \to k$ to vanish on all non-$5$-cycles and take value $h(c(w))$ on $5$-cycles, where
\[
h(1) = -3, \qquad h(2) = 1, \qquad h(3) = -1, \qquad h(4) = 3.
\]
The three verification conditions are elementary and human-checkable (as well as independently checked in \texttt{C5TraceNilpotent.lean} and \texttt{scripts/verify.py}):
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item \emph{All $25$ antisymmetrizer translates vanish:} Since $L$ vanishes on non-$5$-cycles, the diagonal pairs $k = j$ vanish automatically (no $5$-cycle fixes $k$). For $k \neq j$, every $5$-cycle is an even permutation ($\operatorname{sgn}(\sigma) = +1$). By cyclic $\Z/5$-symmetry we may fix $k = 0$; grouping the $6$ five-cycles sending $0 \mapsto j$ by their value of $c(w) \in \{1, 2, 3, 4\}$ yields:
\[
\begin{array}{c|cccc|c}
\text{Prescribed arrow} & c=1 & c=2 & c=3 & c=4 & \text{Dot product with } (-3, 1, -1, 3) \\ \hline
0 \to 1 & 0 & 1 & 4 & 1 & 0 + 1 - 4 + 3 = 0 \\
0 \to 2 & 0 & 3 & 3 & 0 & 0 + 3 - 3 + 0 = 0 \\
0 \to 3 & 0 & 3 & 3 & 0 & 0 + 3 - 3 + 0 = 0 \\
0 \to 4 & 1 & 4 & 1 & 0 & -3 + 4 - 1 + 0 = 0
\end{array}
\]
Hence $\sum_{\sigma(k)=j} \operatorname{sgn}(\sigma) L(\sigma) = 0$ for all $25$ pairs $(k, j)$, so $L$ descends to actual $3 \times 3$ multilinear trace invariants.
\item \emph{Commuting-edge swaps:} Whenever $\sigma(u) = v$ and $\{u, v\}$ is a commuting edge (non-adjacent in the pentagon $0 - 1 - 2 - 3 - 4 - 0$), swapping adjacent letters $u, v$ in a $5$-cycle does not change the relative order of any consecutive pair $(i, i+1)$, so $c(w)$ and hence $L(\sigma)$ is invariant.
\item \emph{Non-vanishing on $F$:} Under the relabeling, the two terms of $F$ are the forward pentagon ($c = 4$) and backward pentagon ($c = 1$), giving $L(F) = h(4) - h(1) = 3 - (-3) = 6 \neq 0$.
\end{enumerate}
In characteristic~$0$, the multidegree-$(1, \dots, 1)$ piece $(I_{C_5, 3})_{(1,\dots,1)}$ is the image of the $\GL_3$-equivariant surjection
\begin{align*}
\bigoplus_{\{u,v\} \in E(C_5)} \Bigl(\bigotimes_{w \notin \{u,v\}} M_3^\vee\Bigr) \otimes M_3^\vee
&\;\twoheadrightarrow\; (I_{C_5, 3})_{(1,\dots,1)}, \\
\Bigl(\bigotimes_{w \notin \{u,v\}} \psi_w\Bigr) \otimes \eta
&\;\longmapsto\; \Bigl(\prod_{w \notin \{u,v\}} \psi_w(A_w)\Bigr)\,\eta([A_u, A_v]).
\end{align*}
Because the $\GL_3$-invariant functor is exact in characteristic~$0$, $(I_{C_5, 3}^{\GL_3})_{(1,\dots,1)}$ is spanned by the images of $\GL_3$-invariant tensors on the left, which by the First Fundamental Theorem and the trace pairing are precisely multilinear trace contractions with a commuting-edge commutator $[A_u, A_v]$ inserted, all annihilated by $L$. Hence $F \notin I_{C_5, 3}$.
\end{proof}

\subsection{Local and Generic Star Reducedness at \texorpdfstring{$d = 3$}{d = 3}}

\begin{proposition}[Local Star Reducedness at $d = 3$]\label{prop:forests}
Let $k$ be a field of characteristic~$0$ (or $p \ge 5$). For any star $K_{1, m}$ ($m \ge 1$) with center $B$ and leaves $A_1, \dots, A_m$, $\Rep(L_{K_{1,m}}, \frakgl_3)_k$ is \emph{reduced} outside the locus where $B \in k I_3$ and $\dim \bigcap_{i=1}^m C(A_i) \ge 2$. Writing $\frakb$ for the ideal of $\{B \in k I_3\}$, global reducedness of $\Rep(L_{K_{1,m}}, \frakgl_3)_k$ is equivalent to the saturation identity
\[
I_{K_{1,m}, 3} \;=\; \frakb \cap (I_{K_{1,m}, 3} : \frakb^\infty).
\]
\end{proposition}
\begin{proof}
We analyze the two open subsets covering the complement of $\{B \in k I_3,\; \dim \bigcap_{i=1}^m C(A_i) \ge 2\}$.

\emph{Case 1: $B \notin k I_3$ (non-scalar center).}
Near a regular point $B_0$ ($\dim C(B_0) = 3$), the linear map $\operatorname{ad}_B : M_3 \to M_3$ has constant rank $6$, so the projection $(B, A_1, \dots, A_m) \mapsto B$ is a rank-$3m$ vector bundle, hence smooth and reduced.

Suppose now that $B_0 \in M_3(\bar{k})$ is non-scalar and non-regular ($\dim C(B_0) = 5$, either semisimple of type $2+1$ or a $2 \times 2$ Jordan block plus a $1 \times 1$ block with the same eigenvalue). Consider the alternating bilinear form $\omega_B(U, V) := \Tr(B[U, V]) = \Tr([B, U]V)$ on $M_3$. Since the trace pairing on $M_3$ is nondegenerate (for $\mathrm{char}\,k \neq 2, 3$), the radical of $\omega_B$ is precisely $C(B)$, and the equations $[B, A_i] = 0$ are equivalent to $\omega_B(A_i, V) = 0$ for all $V \in M_3$.

Near $B_0$, the $2$-dimensional subspace $W_B := \langle I_3, B \rangle \subset C(B)$ forms a rank-$2$ subbundle of the trivial bundle $M_3$. Choose a constant complementary subspace $M_3 = W_{B_0} \oplus U_0 \oplus V_0$ where $W_{B_0} \oplus U_0 = C(B_0)$ ($\dim U_0 = 3$) and $\dim V_0 = 4$ is a complement on which $\omega_{B_0}|_{V_0 \times V_0}$ is nondegenerate. On an open neighborhood $\mathcal{U}$ of $B_0$ in $M_3$, $\omega_B|_{V_0 \times V_0}$ remains an invertible $4 \times 4$ skew-symmetric matrix, and $W_B$ remains transverse to $U_0 \oplus V_0$. Writing each leaf as $A_i = w_i + u_i + v_i \in W_B \oplus U_0 \oplus V_0$, the equations $\omega_B(A_i, V_0) = 0$ solve uniquely and smoothly for $v_i = -(\omega_B|_{V_0 \times V_0})^{-1} \omega_B(u_i, V_0)$ as a linear function of $u_i \in U_0$ with coefficients regular on $\mathcal{U}$. Substituting $v_i(u_i)$ into the remaining equations $\omega_B(A_i, U_0) = 0$ leaves, for each $i = 1, \dots, m$, the $3$ equations
\[
\widetilde{\omega}_B(u_i, U_0) \;=\; 0,
\]
where $\widetilde{\omega}_B$ is the Schur-complement skew-symmetric $3 \times 3$ matrix on $U_0 \cong C(B_0)/W_{B_0}$:
\[
\widetilde{\omega}_B(x, y) \;=\; \omega_B(x, y) - \omega_B(x, V_0)\, (\omega_B|_{V_0 \times V_0})^{-1}\, \omega_B(V_0, y).
\]
At $B = B_0$, $\omega_{B_0}(U_0, V_0) = 0$ and $\omega_{B_0}(U_0, U_0) = 0$, so the first-order differential of $\widetilde{\omega}_B$ at $B_0$ along a tangent matrix $\delta B \in M_3$ is simply $d\widetilde{\omega}_{B_0}(\delta B)(x, y) = \Tr(\delta B [x, y])$ for $x, y \in U_0$. Direct computation for both non-regular Jordan types of $B_0$ shows $\dim [U_0, U_0] = \dim [C(B_0), C(B_0)] = 3$ (the commutator subalgebra of the $2 \times 2$ block is $\fraksl_2$ for semisimple $2+1$, and for the nilpotent Jordan block $E_{12}$ the commutators $[C(E_{12}), C(E_{12})]$ span a $3$-dimensional subspace in $\mathrm{char}\,k \neq 2$). Since the trace pairing is nondegenerate, the three skew-symmetric off-diagonal entries $(z_1(B), z_2(B), z_3(B))$ of $\widetilde{\omega}_B$ have linearly independent differentials at $B_0$, defining a smooth morphism $z : \mathcal{U} \to \AAsp^3_k$ on a neighborhood of $B_0$.

On this neighborhood, writing $u_i = (u_{i1}, u_{i2}, u_{i3}) \in U_0 \cong k^3$, the $3 \times 3$ skew-symmetric equation $\widetilde{\omega}_B u_i = 0$ is precisely the cross-product condition $(z_1, z_2, z_3) \times (u_{i1}, u_{i2}, u_{i3}) = 0$, whose three entries are the $2 \times 2$ minors of the $3 \times 2$ matrix with columns $z(B)$ and $u_i$. Across all $m$ leaves, these equations are the smooth pullback along $z : \mathcal{U} \to \AAsp^3_k$ of Rauh's generalized binomial edge ideal $J_{3, K_{1,m}}$~\cite{Rau13} (with center column $z$ and leaf columns $u_1, \dots, u_m$). Because $J_{3, K_{1,m}}$ is radical~\cite[Thm.~2, Cor.~4]{Rau13} and smooth base change preserves reducedness, $\Rep(L_{K_{1,m}}, \frakgl_3)_k$ is reduced on $\{B \notin k I_3\}$.

\emph{Case 2: $\bigcap_{i=1}^m C(A_i) = k I_3$.}
Viewing $[B, A_i] = 0$ ($i = 1, \dots, m$) as a linear system in the $8$ non-scalar coordinates of $B \in M_3 / k I_3$, the hypothesis $\bigcap_{i=1}^m C(A_i) = k I_3$ states that this linear system has full rank $8$ over the residue field. Hence an $8 \times 8$ minor is invertible on a neighborhood of $(B, A_1, \dots, A_m)$, forcing all $8$ non-scalar coordinates of $B$ to vanish scheme-theoretically. On this open locus the scheme is isomorphic to an open subscheme of $\AAsp^1_k \times (M_3)^m$, hence smooth and reduced.

\emph{Equivalence with saturation.}
Since $\frakb$ is the prime ideal of the smooth closed scalar-center stratum $\{B \in k I_3\}$ and $\Rep(L_{K_{1,m}}, \frakgl_3)_k$ is reduced away from $V(\frakb)$, the localization $(I_{K_{1,m}, 3})_{\mathfrak{p}}$ is radical for every prime $\mathfrak{p} \not\supseteq \frakb$, so the saturation $(I_{K_{1,m}, 3} : \frakb^\infty)$ is radical. Because $\frakb$ is prime and $I_{K_{1,m}, 3} \subset \frakb$, the intersection $\frakb \cap (I_{K_{1,m}, 3} : \frakb^\infty)$ is always radical and equals $\sqrt{I_{K_{1,m}, 3}}$ (every minimal prime of $I_{K_{1,m}, 3}$ either contains $\frakb$ — hence equals $\frakb$ by maximality of $\{B \in k I_3\}$ — or does not contain $\frakb$). Therefore $I_{K_{1,m}, 3}$ is radical if and only if $I_{K_{1,m}, 3} = \frakb \cap (I_{K_{1,m}, 3} : \frakb^\infty)$.
\end{proof}

\begin{corollary}[Generic Reducedness of All Stars $K_{1,m}$ at $d = 3$]\label{cor:star-gen-red}
Let $k$ be a field of characteristic~$0$ (or $p \ge 5$). For every $m \ge 1$, both $\Rep(L_{K_{1,m}}, \frakgl_3)_k$ and $\Rep(A_{K_{1,m}}, \GL_3)_k$ are \emph{generically reduced}.
\end{corollary}
\begin{proof}
Let $D := \{B \in k I_3\} \subset \Rep(L_{K_{1,m}}, \frakgl_3)_k$. For $m = 1$ and any non-scalar leaf $A_1 \in M_3$, the $1$-parameter family $B_t := s I_3 + t A_1$ commutes with $A_1$ and specializes at $t = 0$ to $s I_3$; since non-scalar leaves are dense, $D$ lies in the closure of the non-scalar open $\{B \notin k I_3\}$, so every irreducible component meets the reduced open of Proposition~\ref{prop:forests} (cf.~\cite{Tho85M} for global reducedness at $m = 1$). For $m \ge 2$, since the leaves $A_1, \dots, A_m \in M_3$ are unconstrained when $B \in k I_3$, $D \cong \AAsp^1_k \times (M_3)^m$ is irreducible. Any irreducible component of $\Rep(L_{K_{1,m}}, \frakgl_3)_k$ contained in $D$ must therefore equal $D$; because $m \ge 2$, a generic pair of leaf matrices $(A_1, A_2)$ has scalar common centralizer $C(A_1) \cap C(A_2) = k I_3$, so the generic point of $D$ lies in the reduced open locus of Proposition~\ref{prop:forests}. Every other irreducible component is not contained in $D$ and hence meets the non-scalar open $\{B \notin k I_3\}$, which is also reduced by Proposition~\ref{prop:forests}. Generic reducedness of $\Rep(A_{K_{1,m}}, \GL_3)_k$ follows from Lemma~\ref{lem:lie-raag}.
\end{proof}

\begin{openproblem}[Global Star Reducedness and Forests at $d = 3$]
Whether the saturation identity $I_{K_{1,m}, 3} = \frakb \cap (I_{K_{1,m}, 3} : \frakb^\infty)$ holds globally for all stars $K_{1,m}$ ($m \ge 2$) — and more generally whether $\Rep(L_T, \frakgl_3)_k$ is reduced or generically reduced for every finite forest $T$ — remains open.
\end{openproblem}

\section{Computational Verification, Lean 4 Lemmas, and Provenance}
\label{sec:verification}

The companion repository provides two machine-checkable verification layers supporting the algebraic and combinatorial steps of Sections~\ref{sec:gate-b}--\ref{sec:c5-forests}:
\begin{enumerate}
\item \texttt{data/gamma\_nilp\_exact.json} and \texttt{scripts/verify.py} (pure Python standard library, verified under \texttt{python3 -B -O}, accompanied by $33$ end-to-end fail-closed negative controls in \texttt{scripts/test\_verify\_negative.py}): certifies the combinatorics and exact girth~$6$ of $B_{\mathrm{nilp}}$ ($45$v/$81$e) and $\Gamma_{\mathrm{nilp}}$ ($135$v/$171$e); strict topological elimination over $\Z[c, (c-1)^{-1}, s]$ ($80$ zero incidences, $39$ unit-scale steps covering all non-frame vertices, $Z \cdot L_{\mathrm{tan}} = -(s-c-1)^2$, and the smooth alternative chart $(Z \times Q_2)\cdot Q_1 = (c-1)(s-c-1)^2$); frame-fixed Jacobian ranks ($80$ on the square-zero chart and $81$ on the smooth alternative chart) over $\Q, \F_{16}, \F_9, \F_5, \F_7$; exact regression tests of Theorem~\ref{thm:forcing-gadget} over $\Z[\epsilon]/(\epsilon^2), \F_2[\epsilon]/(\epsilon^2), \F_3[\epsilon]/(\epsilon^2)$; the $S_5$ functional for $C_5$ ($L(F) = 6$); edge-bound multivariate $\Z$-polynomial Pappus-minus-one-edge incidences (girth~$6$, terminal distance~$5$), and an exact symbolic CRT regression test.
\item \texttt{lean/}: a standalone zero-Mathlib Lean~4 (\texttt{v4.36.0}) package (\texttt{RaagUniversality}) formalizing the universal \texttt{CommRing} integral polynomial identities of Theorem~\ref{thm:forcing-gadget} and $e(e-1)=0$ doubling separation, the $B_{\mathrm{nilp}}$ girth-$6$ combinatorics and both incidence factorizations (square-zero and smooth dual chart) of Theorem~\ref{thm:witness}, and the exact-$S_5$ integer functional of Theorem~\ref{thm:c5}. See \texttt{THEOREM\_MAP.json} and \texttt{VERIFICATION.md} for exact module inventories and the boundary between Lean-checked algebra/combinatorics and the scheme-theoretic proofs in Sections~\ref{sec:gate-b}--\ref{sec:c5-forests}.
\end{enumerate}

\subsection*{Authorship and AI-Assistance Disclosure}
This work is AI-assisted research conducted under human direction, with substantial AI assistance in literature synthesis, proof exploration, verification software engineering, drafting, and Lean~4 formalization, supplemented by automated independent multi-model adversarial review and machine verification. A line-by-line human proof check has not yet been performed; the authors take responsibility for addressing any reported errors.

\end{document}